\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage[textwidth=157mm,textheight=238mm,top=29mm,
            headheight=14pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm}

\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{enumitem,booktabs,caption,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{titlesec}
\definecolor{ink}{HTML}{153F54}
\definecolor{sea}{HTML}{00695F}
\definecolor{rust}{HTML}{A33A27}
\definecolor{slate}{HTML}{485761}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
            pdfdisplaydoctitle=true,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Witness Exchanges for Steiner Forests with Component or Facility Budgets},
  pdfauthor={AI-generated research manuscript},
  pdfsubject={AI research candidate. Component quotas, partition duality and root degree.},
  pdfkeywords={minimum q-Steiner forest, k-Sum-of-Steiner, k-median Steiner forest, approximation, balanced exchange}}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1 \fi
\ifdefined\pdftrailerid \pdftrailerid{} \fi
\ifdefined\pdfsuppressptexinfo \pdfsuppressptexinfo=15 \fi
\input{glyphtounicode}
\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\large\bfseries}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt minus 2pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 1pt}{3pt}
\setlist{leftmargin=1.75em,itemsep=3pt,topsep=4pt,parsep=0pt}
\newtheorem{lemma}{Lemma}
\newtheorem*{ksum}{Theorem K1}
\newtheorem*{gap}{Corollary K2}
\newtheorem*{facility}{Theorem F1}
\newtheorem*{balanced}{Theorem F2}
\newcommand{\eps}{\varepsilon}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\LP}{\mathrm{LP}_k}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\calP}{\mathcal P}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsc{doi}:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\noteurl}[2]{\href{https://github.com/LamKappa/research-results/blob/#2/results/steiner-forests/#1/proof.md}{\texttt{steiner-forests/#1/v1}}}
\tikzset{
  tree/.style={line width=.75pt,draw=slate,line cap=round,line join=round},
  term/.style={circle,draw=ink,fill=white,inner sep=0pt,minimum size=5.8pt,line width=.85pt},
  fork/.style={circle,fill=slate,inner sep=0pt,minimum size=3.8pt},
  chosen/.style={circle,fill=ink,draw=ink,inner sep=0pt,minimum size=5.8pt},
  guide/.style={draw=slate,densely dashed,line width=.6pt},
  rededge/.style={draw=rust,line width=1.35pt},
  emphline/.style={draw=sea,line width=1.35pt}
}
\begin{document}

\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Witness Exchanges for Steiner Forests\\[3pt]
with Component or Facility Budgets\par}
\vspace{10pt}
{\large AI-generated research manuscript\par}
\vspace{3pt}
{\small AI research candidate \enspace$\cdot$\enspace Version 1
 \enspace$\cdot$\enspace 13 December 2026\par}
\end{center}
\begin{abstract}
We give deterministic algorithms for two minimum-cost forest problems.
For the \mbox{minimum q-Steiner forest} problem, a rank constraint enforces
the component count. A chain of partitions prices each replacement,
speeds up the search and supplies a dual lower bound. For facility location
with a strict facility budget and opening costs, we prove a balanced
exchange theorem that preserves the degree of a virtual root. In both
total-cost bounds the coefficient on the optimal edge cost is
\(\ln4+\eps\). The facility bound adds the opening cost of the same
optimum with coefficient one.
\end{abstract}

\section{Problems and results}
Let \(G=(V,E)\) be an explicitly given finite undirected graph with nonnegative
rational edge costs in binary. A purchased edge is paid for once, however many paths
use it. Both problems allow Steiner vertices, disconnected inputs and zero
costs. The budget \(k\ge0\) is an input integer. There are no prescribed demand
pairs. We write \(L\) for the total input bit length, including any supplied
precision parameter.

\step{Component budget}
In \(k\)-Sum-of-Steiner, a set \(T\) of \(n\ge1\) terminals must be spanned
by exactly \(k\) trees, each containing a terminal, where \(1\le k\le n\).
Singletons count. Denote the minimum cost by \(\OPT\). Write \(s=n-k\), the number
of merges needed if the terminals start as singletons.

\begin{ksum}\label{thm:K1}
For each rational \(0<\eps\le1\), a deterministic algorithm detects infeasibility
or returns a forest of cost \(C\) and a feasible dual solution of value \(D\)
for the partition relaxation in Section~\ref{sec:refund}, with
\[
 D\le\LP\le\OPT\le C\le(\ln4+\eps)D .
\]
The dual has support on a chain of at most \(s\) partitions. The bit
complexity is \(2^{2^{O(1/\eps)}}\poly(L)\), with polynomial degree independent
of \(\eps\).
\end{ksum}

\begin{gap}
For every feasible instance, \(\OPT\le(\ln4)\LP\).
\end{gap}

\step{Facility budget}
In \(k\)-median Steiner forest, \(J\subseteq V\) is a set of clients and
\(W\subseteq V\) a set of sites with nonnegative binary rational opening
costs \(\phi_f\). Choose \(O\subseteq W\), \(|O|\le k\), and edges \(F\)
that connect every client to some site in \(O\). Minimize
\(c(F)+\phi(O)\), where \(\phi(O)=\sum_{f\in O}\phi_f\).
A client can be a site. Closed sites can carry paths. There is no separate
assignment charge.

\begin{facility}
Fix a rational \(0<\eps\le1\). A deterministic polynomial-time algorithm in
the bit model detects infeasibility or returns a feasible \(F,O\) with
\[
 c(F)+\phi(O)\le(\ln4+\eps)C^\ast+F^\ast ,
\]
where \(C^\ast\) and \(F^\ast\) are the edge and opening costs of the same optimum.
\end{facility}

\newpage
\markright{Two exchange problems}
\subsection{What changes when the budget counts facilities?}

A tree joining a set of labels can be represented by a spanning tree on
those labels. Each edge of the latter tree, called a \emph{witness}, stands
for the path between its endpoints in the original tree. This separates the
combinatorics of replacement from the cost of shared paths.

For K1 we keep \(s\) acyclic witnesses. A candidate can be inserted first
and the cheapest compatible old witnesses retained. For F1 we replace
facility labels by a virtual root \(o\). A witness incident to \(o\) records
a site. We must now preserve a count as well as acyclicity. For example,
both trees
\[
 X=\{ob,oc,ab\},\qquad Y=\{oa,ob,bc\}
\]
have root degree two on \(\{o,a,b,c\}\). Removing \(ab\) from \(X\) and inserting \(oa\)
raises that degree, while inserting \(bc\) creates a cycle. Even a single
old edge need not admit an exchange with a single new one.

For \(1\le k\le n\), the optimal costs agree when \(J=W=T\) and
openings are free. One terminal per tree can serve as a site. Conversely,
after removing cycles and components without clients, a network with at
most \(k\) open sites has at most \(k\) client trees. If it has fewer, some
tree contains two terminals. Cutting any edge between them increases the
count by one with no increase in cost. For arbitrary \(W\), such a cut can
leave clients without a site.

Our remedy groups connected parts of the comparison tree. The slightly
more general coloring below is needed because contraction can bring an
unmarked edge to the root. We use \(r(A)\) for the number of red edges in
an edge set \(A\).

\begin{balanced}\label{thm:F2}
Let \(p\ge1\) be integral. Let \(X,Y\) be spanning trees on the same vertices with disjoint edge
identities. Parallel copies are allowed. Both trees have \(b\) red edges,
all incident to \(o\). Blue edges may also meet \(o\). Partition \(Y\) into
nonempty connected edge blocks of at most \(p\) edges, each containing at
most one red edge. There are partitions \(Y=\dot\bigcup_j I_j\) and
\(X=\dot\bigcup_j D_j\) such that each \(I_j\) is a union of at most
\(p+1\) blocks and
\[
 |I_j|=|D_j|,\qquad r(I_j)=r(D_j),\qquad
 (X\setminus D_j)\cup I_j\ \text{is a spanning tree}.
\]
\end{balanced}

Each exchange is measured against the \emph{same} \(X\). We can therefore
sum the savings of the individual moves, although we execute only one.
Section~\ref{sec:balanced} proves F2 by finding one two-way exchange and
contracting the old edges it removes. Section~\ref{sec:fac} applies it to F1.

\subsection{Context and scope}

Ravi's bound for the minimum \(q\)-Steiner forest problem with at most
\(q=k\) trees is \mbox{\(2(1-1/(n-k+1))\)} in our notation~\cite[Theorem~1]{ravi}.
Splitting trees makes the two count conventions equivalent. For the
facility problem without opening costs, Lai and Xu~\cite{lai} give
\(2-1/|J|\) for nonempty \(J\) on a complete graph. On connected inputs,
shortest-path completion preserves the optimum. Both earlier bounds can
be smaller in small instances.

We use the restricted-tree idea of Borchers and Du~\cite{bd}, the
harmonic witness analysis for Steiner tree~\cite{bgrs,gorz} and the
local-search framework of Traub and Zenklusen~\cite[Section~3]{tz}.
The partition formulation for a single tree is discussed
in~\cite{ckp}. The two budgets lead to different extensions of this machinery.
Only K1 places precision outside the polynomial degree. F1 gives a bound
on the total cost and does not imply \(\phi(O)\le F^\ast\).

This paper develops the arguments of the two versioned notes~\cite{knote,fnote}.
We keep their claim identifiers throughout.

\newpage
\section{Small trees and shared paths}\label{sec:pieces}
\markright{Cutting a tree}

A \emph{piece} is a rooted full binary tree with distinct leaf labels.
Each leaf is fixed at the vertex it labels. Internal nodes may occupy
any vertices in the same input component. Positions may coincide.
An edge between positions \(u,v\) has price \(\ell(u,v)\), the shortest-path
distance. Fix a realizing path for every finite distance, using the empty path
at a repeated position. Write \(c(P)\) for the sum of edge prices of a piece
\(P\), counting copies separately. For a set \(K\) of at least two terminals
in one component, \(c(K)\) denotes its minimum Steiner tree cost in \(G\).
The tree may pass through terminals outside \(K\).

\step{Realization in the graph}
The paths for different copies may meet or even coincide. Their union
retains all connections claimed by the witnesses and costs at most the
sum of the prices. Delete cycles and terminal-free components, always
retaining isolated terminals. In K1 a forest with at most \(k\) components
can then be split as in Section~1.1. Thus feasibility amounts to having at
most \(k\) input components containing terminals. Take a spanning tree in
each such component for sufficiency.

This also proves that the minimum cost in K1 equals the minimum sum of
independently priced Steiner trees over partitions into \(k\) nonempty sets.
Take the union and split for one direction, and use the terminal sets of
the forest components for the other. A singleton costs zero. This argument
can change the partition, for instance when a shortest path passes through
a terminal assigned to another tree.

\subsection{Cutting without introducing new labels}

We say that pieces \emph{connect} \(K\) if their label sets are subsets of \(K\)
and making each set a clique connects \(K\). Height and depth count edges.

\begin{lemma}[Depth cuts]\label{lem:cuts}
For every integer \(h\ge1\), a tree of cost \(c\) spanning the labels \(K\)
can be replaced by pieces connecting \(K\), of heights at most \(h\) and total
price at most \((1+1/h)c\). Each piece has between \(2\) and \(2^h\) leaves.
The sum of their leaf counts minus one per piece is \(|K|-1\).
\end{lemma}
\begin{proof}
Prune unlabelled tips. Make the labels in \(K\) leaves using zero-length copies,
root the tree and resolve high degrees into binary forks at the same
position. Shortcut unary nodes. For two labels we may put the root at a
copy of either endpoint. These operations do not increase cost.

For a rooted subtree \(U\), let \(R(U)\) be its maximum root-to-leaf length
and let \(\lambda_v\) be the distance in the tree from \(v\) to its nearest
descendant leaf. Then
\begin{equation}\label{eq:nearest}
 \sum_{v\text{ internal in } U}\lambda_v\le c(U)-R(U).
\end{equation}
For a leaf both sides vanish. At a fork, let \(a,b\) be the two maximum
branch lengths including the edges to the children. The two inductive
bounds leave \(a+b\) of the cost unused. This pays for the nearest leaf at
the fork, at distance at most \(\min(a,b)\), and reserves \(\max(a,b)\).

Fix one label order for ties. Cut at all internal nodes of positive depth
in one residue class modulo \(h\). A cut at \(v\) starts a lower piece.
In the upper piece replace the subtree by the chosen leaf of \(v\), combining
the path to that leaf with the incoming edge. The new edge costs at most
the old edge plus \(\lambda_v\). A further cut along this path chooses the
same leaf. Thus consecutive pieces share the intended label, and disjoint
cut subtrees give distinct labels inside a piece.

Every cut adds one label occurrence and one piece (Figure~\ref{fig:cut}). The pieces have the
claimed heights, including the first band starting at depth zero. Over all
\(h\) choices of residue the added cost is at most \(c\) by~\eqref{eq:nearest}.
Choose the cheapest residue.
\end{proof}

\newpage
\markright{Harmonic witnesses}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \begin{scope}
  \node at (1.95,.65) {\textit{Original tree}};
  \coordinate (rt) at (2,0);
  \coordinate (u) at (1,-.78);
  \coordinate (v) at (1.7,-1.56);
  \coordinate (z) at (3.1,-.78);
  \draw[tree] (u)--(rt)--(z) (u)--(.25,-1.56) (v)--(2.25,-2.37)
       (2.75,-1.56)--(z)--(3.75,-1.56);
  \draw[emphline] (u)--(v)--(1.15,-2.37);
  \foreach \i in {rt,u,z}{\node[fork] at (\i) {};}
  \node[fork,label={[label distance=4pt]right:$v$}] at (v) {};
  \draw[guide] (1.7,-1.56) circle[radius=.18cm];
  \foreach \i/\x/\y in {a/.25/-1.56,b/1.15/-2.37,c/2.25/-2.37,d/2.75/-1.56,e/3.75/-1.56}
      \node[term,label=below:$\i$] at (\x,\y) {};
 \end{scope}
 \draw[slate,-{Stealth[length=2mm]}] (4.2,-1.05)--(5.1,-1.05);
 \begin{scope}[xshift=5.5cm]
  \node at (1.9,.65) {\textit{Upper piece}};
  \draw[tree] (.1,-1.56)--(.75,-.78)--(1.9,0)--(3.05,-.78)
          --(3.7,-1.56) (3.05,-.78)--(2.4,-1.56);
  \draw[emphline] (.75,-.78)--(1.4,-1.56);
  \foreach \x/\y in {.75/-.78,1.9/0,3.05/-.78}{\node[fork] at (\x,\y) {};}
  \foreach \i/\x in {a/.1,b/1.4,d/2.4,e/3.7}{\node[term,label=below:$\i$] at (\x,-1.56) {};}
  \node at (1.9,-2.66) {\(\{ab,bd,de\}\)};
 \end{scope}
 \begin{scope}[xshift=10.65cm]
  \node at (1,.65) {\textit{Lower piece}};
  \draw[tree] (1,-.78)--(1.7,-1.56);
  \draw[emphline] (1,-.78)--(.3,-1.56);
  \node[fork,label=above:$v$] at (1,-.78) {};
  \foreach \i/\x in {b/.3,c/1.7}{\node[term,label=below:$\i$] at (\x,-1.56) {};}
  \node at (1,-2.66) {\(\{bc\}\)};
 \end{scope}
\end{tikzpicture}
\captionof{figure}{A cut at \(v\) for \(h=2\). The upper piece uses a shortcut to
the nearest leaf \(b\). Only the segment from \(v\) to \(b\) is charged twice
before shortcutting. The displayed witness sets form one tree through \(b\).}
\label{fig:cut}
\end{center}

\subsection{From a piece to a witness tree}

At each fork choose one child. The \emph{anchor} of a node is the leaf reached
by following the chosen children. At every fork add one witness joining
the anchors of its two children. This joins two disjoint trees inductively,
so the witnesses form a spanning tree on the labels. Each witness uses
its unique path in the piece. In Figure~\ref{fig:cut}, choosing \(b\) and \(d\)
as the two child anchors at the upper root gives the witness \(bd\).

For an edge \(e\) of price \(\ell_e\), let \(m_e\) count its witness paths.
Write \(H_j=\sum_{i=1}^j1/i\) and \(H_0=0\).
\begin{lemma}[Harmonic charge]\label{lem:witness}
A piece \(P\) of height at most \(h\) has a choice of anchors satisfying
\[
 \sum_{e\in P}\ell_e H_{m_e}\le A_h c(P),
 \qquad A_h=\sum_{j=0}^{h-1}\frac{2^{-j}}{j+1}<2\ln2=\ln4 .
\]
\end{lemma}
\begin{proof}
Choose independently and uniformly at the forks. An edge ending at depth
\(d\) is used by the witness at its parent fork. For the next \(j\) ancestors
to use it, the intervening \(j\) choices must point down its branch. After
the first miss no higher witness uses it. Thus
\(\Pr[m_e\ge j+1]=2^{-j}\) for \(0\le j<d\), and \(m_e\le d\).
Summing these tails with coefficients \(1/(j+1)\) gives
\(\mathbb E H_{m_e}=A_d\). The infinite series sums to
\(-2\ln(1-1/2)\). Linearity of expectation proves the claim.
\end{proof}

\subsection{The price of deleting old witnesses}

Every purchase uses fresh edge copies. Keep a copy while any of its witnesses
remains. With \(m_e\) now denoting the current load, write
\begin{equation}\label{eq:shares}
 B=\sum_{m_e>0}\ell_e,\qquad
 \Phi_E=\sum_e\ell_e H_{m_e},\qquad
 w_j=\sum_{e\text{ used by }j}\frac{\ell_e}{m_e}.
\end{equation}
Then \(\sum_jw_j=B\le\Phi_E\). Removing \(a\) of \(m\) users reduces a
multiplier by \(H_m-H_{m-a}\ge a/m\). Deleting a set of witnesses therefore
releases at least its total share. This remains true when several deleted
paths share an edge. If two paths use a unit edge, deleting one releases
\(1/2\) and deleting both releases \(3/2\), at least their joint share of one.

In both algorithms set \(h=\lceil8/\eps\rceil\), \(p=2^h\) and \(\delta=1/h\).
The search uses ordinary pieces of height at most \(h\) with at least two
leaves, labelled by terminals in K1 and clients in F1. We enumerate anchor
choices. The coins in Lemma~\ref{lem:witness} are used only in the analysis.

\newpage
\section{A partition relaxation and an exact refund}\label{sec:refund}
\markright{Partitions and refunds}
In K1 we need \(s=n-k\) acyclic witnesses on \(T\). First consider an
arbitrary partition \(\calP\) of \(T\). If we identify every part to a point,
the number of further merges needed is \(d_{\calP}=(|\calP|-k)_+\), where
\(x_+=\max\{x,0\}\). A tree on a label set \(K\) could merge many more parts
than necessary. Its contribution is capped at the residual demand.
\begin{equation}\label{eq:cap}
 r_{\calP}(K)=|\{U\in\calP:U\cap K\ne\varnothing\}|-1,\qquad
 b_{\calP}(K)=\min\{d_{\calP}, r_{\calP}(K)\}.
\end{equation}
Use all \(K\subseteq T\) of size at least two lying in one input component.
The primal and dual linear programs are
\begin{equation}\label{eq:LP}
\begin{aligned}
 \LP&=\min_{x\ge0}\left\{\sum_K c(K)x_K:
     \ \sum_K b_{\calP}(K)x_K\ge d_{\calP}\quad\forall\calP\right\},\\
 D_{\max}&=\max_{y\ge0}\left\{\sum_{\calP} d_{\calP}y_{\calP}:
     \ \sum_{\calP} b_{\calP}(K)y_{\calP}\le c(K)\quad\forall K\right\}.
\end{aligned}
\end{equation}
The nonsingleton terminal sets of an optimal forest give an integral
primal solution of cost at most \(\OPT\). Identifying the parts touched by
each of these sets leaves at most \(k\) parts. Hence their uncapped ranks
sum to at least \(d_{\calP}\). If a term reaches the cap, that term already
suffices. Thus \(\LP\le\OPT\).

Conversely, for an integral feasible vector, join each positive column's
labels into a clique. If the resulting component partition had more than
\(k\) parts, its constraint would have zero left side and positive demand.
Realize the columns by trees and split as in Section~\ref{sec:pieces}.
This proves equality of the integer optimum and \(\OPT\). The algorithm
never has to solve~\eqref{eq:LP} or evaluate the column costs.

\step{The role of the cap}
With \(k=|T|-1\), the singleton partition needs just one merge. Consider a star
with four terminal leaves and unit edges, with \(k=3\). Without the cap,
weight \(1/3\) on the column of all four leaves would satisfy the only
positive demand at cost \(4/3\). Joining any two leaves costs two. The
cap limits the contribution of that column to one per unit of weight.

\subsection{Insertion before deletion}

Suppose the instance is feasible and \(s>0\). Maintain a forest \(S\) of
exactly \(s\) abstract witness edges on \(T\), with the shares in~\eqref{eq:shares}.
An edge receives a fresh identity at insertion. Copies of the same pair are
parallel, so two cannot belong to a forest. At price \(t\ge0\) let
\(S_{\le t}=\{j\in S:w_j\le t\}\), \(m(t)=|S_{\le t}|\), and let \(\calP_t\) be
its component partition, with isolated terminals included. Then
\(d_{\calP_t}=s-m(t)\).

For a piece \(P\) of height at most \(h\) on a label set \(K\) with \(|K|\ge2\), take a
witness tree as in Lemma~\ref{lem:witness}. If it has more than \(s\) edges,
keep any \(s\) of them. Insert these edges first. Scan the old edges in
nondecreasing order of \(w_j\), accepting each that preserves acyclicity
until size \(s\) is reached. The scan always succeeds since the old edges
alone have rank \(s\). Denote the sum of the discarded old shares by \(R(K)\).

\begin{lemma}[Refund identity]\label{lem:refund}
The refund depends on the new piece only through \(K\). In fact,
\begin{equation}\label{eq:refund}
 R(K)=\int_0^\infty b_{\calP_t}(K)\,dt,\qquad
 B=\int_0^\infty d_{\calP_t}\,dt .
\end{equation}
The decrease in \(\Phi_E\) is at least \(R(K)-A_h c(P)\).
\end{lemma}

\newpage
\markright{The refund identity}
\begin{proof}[Proof of Lemma~\ref{lem:refund}]
First suppose the entire new tree fits. After scanning the light edges
\(S_{\le t}\), the number accepted, including the insertion, is
\[
 \min\{s,\,m(t)+r_{\calP_t}(K)\}.
\]
Indeed, unless the quota stops the scan, the accepted forest is maximal
in the union of the light edges and the new tree. Contracting the light
forest shows that the latter joins exactly the parts touched by \(K\).
The number of old edges above \(t\) still needed is \(s\) minus the displayed
quantity. Subtracting this number from \(s-m(t)\) gives \(b_{\calP_t}(K)\)
discarded edges above \(t\).

If the new tree is truncated, all old edges are discarded. Each light
edge can reduce the number of parts meeting \(K\) by at most one. Thus
\(r_{\calP_t}(K)\ge |K|-1-m(t)\ge s-m(t)\), giving exactly the same count.
Integrating counts of edges above \(t\) gives both identities, including
ties and zero prices. The old copies release at least \(R(K)\) by
Section~2.3. Keeping fewer witnesses only lowers the new harmonic charge.
\end{proof}

\begin{center}
\begin{tikzpicture}[font=\small,tree]
\begin{scope}[shift={(0,.2)}]
 \node at (2.25,2.6) {\textit{Old forest \(S\)}};
 \draw[tree] (0,1.65)--node[above]{$1$}(1.5,1.65)
        --node[above]{$2$}(3,1.65)--node[above]{$4$}(4.5,1.65);
 \draw[tree] (1.5,.2)--node[above]{$6$}(3,.2);
 \foreach \i/\x/\y in {a/0/1.65,b/1.5/1.65,e/1.5/.2,f/3/.2}
       \node[chosen,label=below:$\i$] at (\x,\y) {};
 \foreach \i/\x in {c/3,d/4.5}
       \node[term,label=below:$\i$] at (\x,1.65) {};
\end{scope}
\begin{scope}[shift={(6.6,0)},x=.88cm,y=.64cm]
 \draw[slate,-{Stealth[length=1.6mm]}] (-.22,0)--(6.58,0) node[right] {$t$};
 \draw[slate,-{Stealth[length=1.6mm]}] (0,-.1)--(0,4.7);
 \foreach \x in {0,1,2,4,6}{
    \draw[slate] (\x,.06)--(\x,-.06) node[below] {\(\x\)};}
 \foreach \y in {1,...,4}{
    \draw[slate] (.05,\y)--(-.05,\y) node[left] {\(\y\)};}
 \foreach \x/\y in {1/3,2/2,4/1,6/1}{\draw[black!25,dotted] (\x,0)--(\x,\y);}
 \draw[slate,line width=1pt,dashed]
    (0,4)--(1,4)--(1,3)--(2,3)--(2,2)--(4,2)--(4,1)--(6,1)--(6,0);
 \draw[emphline]
    (0,3)--(1,3)--(1,2)--(4,2)--(4,1)--(6,1)--(6,0);
 \node[slate,anchor=west] at (1.2,4.05) {\(d_{\mathcal P_t}\)};
 \draw[sea,thin,-{Stealth[length=1.25mm]}] (3.92,3.18)--(3.52,2.08);
 \node[sea,anchor=west] at (3.91,3.19) {\(b_{\mathcal P_t}(K)\)};
\end{scope}
\end{tikzpicture}
\captionof{figure}{Refund for \(K=\{a,b,e,f\}\) (filled), \(n=6\), \(k=2\).
The solid refund curve coincides with the dashed demand curve on
\([2,6)\). On \([4,6)\) the piece meets three parts but only one merge
is needed. The refund is \(3\cdot1+2\cdot3+1\cdot2=11\) out of \(13\).
Only \(bc\), of weight \(2\), is retained.}\label{fig:refund}
\end{center}

\section{Searching without enumerating terminal subsets}\label{sec:search}
The search must compete with every assignment of terminals to the leaves
of a piece. Its output is one move with actual potential decrease \(g\),
allowing a null move with \(g=0\). We will guarantee, simultaneously for
every eligible \(P\) with label set \(K\),
\begin{equation}\label{eq:search}
                 g\ge (1-\delta)R(K)-A_h c(P).
\end{equation}
The accuracy loss falls on the refund alone. A small difference between a
large refund and a large insertion cost needs no relative approximation.

\step{A grid for the refund}
Guess \(\omega\) among the positive old shares. Put \(M=ph\) and \(t_i=i\omega/M\)
for \(1\le i\le M\). The right sum
\[
             \widehat R_{\omega}(K)=\frac{\omega}{M}\sum_{i=1}^M b_{\calP_{t_i}}(K)
\]
is at most \(R(K)\) by monotonicity. If \(R(K)>0\), choose the guess equal
to the largest discarded share. Each discarded share loses at most \(\omega/M\)
in the sum, even when it lies on a grid point. There are at most \(p\)
such shares, so the loss is at most \(p\omega/M\le\delta R(K)\).
If \(R(K)=0\), the null move already gives~\eqref{eq:search}.

\newpage
\markright{Finding a move}
\subsection{One coloring for all thresholds}\label{sec:hash}

For a fixed guess \(\omega\), associate to terminal \(u\) the objects
\[
        (0,u),\quad (1,\calP_{t_1}(u)),\quad\ldots,\quad
        (M,\calP_{t_M}(u)),
\]
where \(\calP_t(u)\) is its part. The universe has size \(U\le n(M+1)\).
A piece touches at most \(a=p(M+1)\) distinct objects. We need a family
of maps into \(a^2\) colors such that, for every set of at most \(a\)
objects, some map is injective on that set. The layer indexed by zero
distinguishes terminals even if they belong to the same part at every
sampled threshold.

Here is an elementary perfect hash family (see also~\cite{nss}). Number
the objects from zero. If \(U\le a^2\), use the identity. Otherwise find
a prime \(U\le P'<2U\) by trial division, using Bertrand's postulate.
Enumerate the maps
\[
 x\longmapsto ((\alpha x+\beta)\bmod P')\bmod a^2,
 \qquad 1\le\alpha<P',\quad 0\le\beta<P'.
\]
For a uniform choice of parameters, two distinct inputs have uniform
ordered distinct images modulo \(P'\), by solving for \(\alpha,\beta\).
Their collision probability is at most
\((\lceil P'/a^2\rceil-1)/(P'-1)\le1/a^2\).
A union bound over the pairs in the target set proves the assertion.

\subsection{Recovering an actual piece from a color table}

Enumerate \(\omega\), a map, an ordered full binary shape of height at most \(h\)
with at least two leaves, and a table with one column of \(M+1\) colors
per leaf. Require the colors in row zero to be distinct. In row \(i>0\),
let \(z_i\) be the number of distinct colors. The table assigns the value
\[
          \widetilde R=\frac{\omega}{M}\sum_{i=1}^M
                     \min\{d_{\calP_{t_i}},z_i-1\}.
\]
Two labels in the same part have the same color in that row. Extra
collisions only lower the count. Thus every assignment matching this table
has refund at least \(\widetilde R\). For a map injective on the target
objects the target's own table gives exactly \(\widehat R_{\omega}(K)\).

\step{Minimum price for a table}
Compare each terminal's full color vector to each column to build its
list of compatible terminals. For leaf \(v\), let \(D_v(x)=0\) if \(x\)
is on its list and \(+\infty\) otherwise. For an internal node at \(x\),
compute
\begin{equation}\label{eq:dp}
 D_v(x)=\sum_{u\text{ child of }v}\min_{y:\ell(x,y)<\infty}
                      \bigl(D_u(y)+\ell(x,y)\bigr).
\end{equation}
Once the parent position is fixed, the two subproblems are independent.
Their leaf sets cannot clash by row zero. Minimize at the root and backtrack
if finite. Internal positions can coincide. This minimizes the raw price
of the piece, with no harmonic multipliers in the recurrence.

For each returned piece, enumerate anchor choices, use the insertion scan,
and measure the actual decrease. Choose the best of these moves and zero.
For any target, its separating table returns a piece of no greater price.
Its refund is at least the target's sampled refund. Apply
Lemmas~\ref{lem:witness} and~\ref{lem:refund} to this returned piece to
obtain~\eqref{eq:search}.

\newpage
\section{From a stopping rule to a dual certificate}\label{sec:dual}
\markright{Stopping and duality}

Initialize \(S\) by Kruskal's algorithm on all finite terminal distances,
stopping after \(s\) edges. Give each edge a private copy of its path with
load one. Feasibility ensures enough rank. Doubling each optimal tree and
shortcutting the walk in order of first visits gives one terminal tree per
component. Their total price is at most \(2\OPT\), so the initial
\(\Phi_E=B\le2\OPT\).

If \(s=0\), return singletons. If the initial price is zero, return its
physical realization. In either case return the zero dual. Otherwise
\(\OPT>0\). Recompute shares and run Section~\ref{sec:search} at each step,
with a fixed order for all ties. Execute the chosen move only when
\begin{equation}\label{eq:tau}
                     g>\tau,\qquad \tau=\delta B/s .
\end{equation}
After every move, retire the unused copies and recompute the remaining
loads. This preserves the entire path of each surviving witness.
The physical cost after realization is at most \(B\), so
\(\Phi_E\ge B\ge\OPT\). The total decrease is at most \(\OPT\) and each
accepted step gains more than \(\delta\OPT/s\). At most \(s/\delta\) moves
are accepted.

\subsection{Paying the stopping tolerance once}

Set \(\mu=\tau/(1-\delta)\) at termination. First consider only a search
piece \(P\) of height at most \(h\) on a terminal set \(K\), \(2\le |K|\le p\).
For every such piece we have
\begin{equation}\label{eq:trim}
    (1-\delta)\int_\mu^\infty b_{\calP_t}(K)\,dt\le A_h c(P).
\end{equation}
If the integral is zero, this is immediate. Otherwise the nonincreasing
integer count is at least one throughout \([0,\mu)\). Consequently the
left side is at most \((1-\delta)R(K)-\tau\), which is at most \(A_hc(P)\)
by~\eqref{eq:search} and~\eqref{eq:tau}. Removing the same interval for all
pieces avoids summing a separate additive error for each column.

For partitions of positive demand define
\begin{equation}\label{eq:dual}
 y_{\calP}=\frac{1-\delta}{A_h(1+\delta)}
               \operatorname{length}\{t\ge\mu:\calP_t=\calP\}.
\end{equation}
All other coordinates are zero. This chain has at most \(s\) positive
coordinates, given by the intervals before successive distinct positive
old shares. Sorting the shares suffices to compute the endpoints.
If some shares vanish, the chain starts with their edges already present.

\begin{lemma}\label{lem:feas}
The vector in~\eqref{eq:dual} is feasible for the dual in~\eqref{eq:LP}.
\end{lemma}
\begin{proof}
Now consider any column \(K\), however large. Apply Lemma~\ref{lem:cuts}
to a minimum tree for \(K\), obtaining pieces \(P_i\) of height at most
\(h\) on sets \(K_i\). In every
partition their joint connections merge all the parts touched by \(K\).
Thus \(r_{\calP}(K)\le\sum_i r_{\calP}(K_i)\), and the inequality persists
when each term is capped at the same \(d_{\calP}\). Integrating and
applying~\eqref{eq:trim} gives
\[
 \sum_{\calP} b_{\calP}(K)y_{\calP}
 \le \frac{\sum_i c(P_i)}{1+\delta}\le c(K).\qedhere
\]
\end{proof}

\newpage
\markright{Cost and bit complexity}
\subsection{Finishing the component bound}

The chain initially carries total demand integral \(B\). Discarding
\([0,\mu)\) removes at most \(s\mu\), since there are only \(s\) old edges.
The resulting dual value satisfies
\begin{equation}\label{eq:objective}
 D=\sum_{\calP}d_{\calP}y_{\calP}
 \ge \frac{(1-\delta)(B-s\mu)}{A_h(1+\delta)}
 = \frac{1-2\delta}{A_h(1+\delta)}B .
\end{equation}
Expand all live paths and split as in Section~\ref{sec:pieces}. The returned
cost is at most \(B\). By Lemma~\ref{lem:feas}, weak duality, and the primal
comparison in Section~\ref{sec:refund},
\[
 D\le\LP\le\OPT\le C\le B
 \le A_h\frac{h+1}{h-2}D\le(\ln4+\eps)D .
\]
For the last inequality, \(h-2\ge6/\eps\), so
\(3\ln4/(h-2)\le\eps\). This proves the approximation in K1. The same
relaxation is used at every precision. For each fixed feasible input we
have \(\OPT\le(\ln4+\eps)\LP\) for every admissible \(\eps\), proving K2 by
taking the limit. This argument also covers \(\LP=0\).

When \(D>0\), the ratio \(C/D\) is an instance-specific upper bound on the
approximation ratio. Feasibility of \(y\) follows from the search guarantee
for every small piece. The value \(D\) can be read from this short
chain even though the dual has constraints for sets of all sizes.
We do not obtain a separation oracle for arbitrary dual vectors or an
algorithm that attains the limiting factor at zero tolerance.

\subsection{Bit complexity of K1}

Let \(N=|V|\). All distances and realizing paths can be computed in polynomial
time. For one iteration there are at most \(s\) choices of \(\omega\), and
\(O(U^2)\) maps per choice. Ordered binary shapes with at most \(p\) leaves
can be encoded by a preorder traversal with one bit per node, giving
\(2^{O(p)}\) choices including anchor patterns. A table has at most \(a\)
entries from \(a^2\) colors. Thus at most \(2^{O(a\log a)}\) tables suffice
per shape and map.

Building the leaf lists takes \(O(np(M+1))\) color comparisons per table.
With these lists available, recurrence~\eqref{eq:dp} takes \(O(pN^2)\)
additions and comparisons. Sorting, finding components, reconstructing
paths and evaluating one move all take \(\poly(L,p,h)\) bit operations.

To see the size of the numbers, scale costs by the product of their
denominators. Simple paths suffice for finite distances. Each live piece
still has a witness, so at most \(s\) pieces of \(O(p)\) edges remain.
The product used for scaling has \(O(L)\) bits. Each scaled path length
is bounded by \(N\) times the largest scaled edge cost. Loads never
exceed \(h\). Recompute shares from the current paths using
\(h!\) as a common denominator. The grid and the cutoff add factors from
\(M,h,s,h-1\), and \(2^{h-1}h!\) clears the denominator of \(A_h\).
All bit lengths are polynomial in \(L,p,h\).
Divide the output cost and the dual coordinates by the scaling factor. Including the iteration bound and using
\(a=p(ph+1)\), the total bit bound is
\[
       2^{O(a\log a)}\poly(L,p,h)
       =2^{\,2^{O(1/\eps)}}\poly(L).
\]
This completes K1. No step needs an irrational comparison.

\newpage
\section{Balanced exchanges at a common root}\label{sec:balanced}
\markright{The red-row polynomial}

We now prove Theorem F2. We first find a nonempty union \(I\) of at most
\(p+1\) blocks of \(Y\) and an equally large edge set \(D\) in \(X\), with
\(r(D)=r(I)\), for which \emph{both} exchanges are trees. The reverse
exchange will allow recursion even though the final statement requires
only the forward exchanges. The search will enumerate exchanges directly.

\subsection{Recording the number of red rows}

Orient both trees away from \(o\) and delete the root row from their
incidence matrices, taking a positive entry at the head. The resulting
square matrices \(N_X,N_Y\) are invertible by leaf elimination. Work over
the rationals and write \(M=N_X^{-1}N_Y\), with rows indexed by \(X\)
and columns by \(Y\). For \(I\subseteq Y\), multiply \(M_{ef}\) by an
indeterminate \(t\) precisely when \(e\) is red and \(f\in I\).
Call the result \(M_t\), and put
\[
                   f_I(t)=\det(M_t)/\det M .
\]

\begin{lemma}[Two-way test]\label{lem:test}
If the coefficient of \(t^{r(I)}\) in \(f_I(t)\) is nonzero, there is a set
\(D\subseteq X\) of size \(|I|\) with \(r(D)=r(I)\) such that both
\((X\setminus D)\cup I\) and \((Y\setminus I)\cup D\) are spanning trees.
\end{lemma}
\begin{proof}
Expand along the columns \(I\). The summand indexed by a row set \(D\) of
size \(|I|\) in the numerator is
\[
          \pm t^{r(D)} \det M[D,I]\,\det M[X\setminus D,Y\setminus I].
\]
Some summand at the desired degree has both minors nonzero. In \(X\)
coordinates the old columns are the identity. Completing each minor by
the corresponding identity columns gives the two reduced incidence
determinants in these coordinates, up to sign. Nonsingularity at this
size is equivalent to being a spanning tree.
\end{proof}

\step{A path formula}
Number the old red edges \(ox_i\), \(1\le i\le b\). Give a vertex \(v\)
label \(a(v)=i\) when its \(X\)-path from \(o\) starts with \(ox_i\) and
label zero otherwise, including \(a(o)=0\). Write \(e_1,\dots,e_b\) for
the unit vectors and \(e_0=0\). Then
\begin{equation}\label{eq:poly}
 \begin{aligned}
 f_I(t)&=\det(\Id_b+(t-1)P_I),\\
 (P_I)_{\cdot i}&=\sum_{uv\in I\cap Y[o,x_i]}
                       (e_{a(v)}-e_{a(u)}).
 \end{aligned}
\end{equation}
Indeed, rows outside the old red set are identity rows in \(M_tM^{-1}\).
The red entries of column \(uv\) of \(M\) give the signed red edges on
the \(X\)-path from \(u\) to \(v\), namely \(e_{a(v)}-e_{a(u)}\).
Column \(ox_i\) of \(M^{-1}\) describes the directed \(Y\)-path from \(o\)
to \(x_i\). Expanding along the identity rows gives~\eqref{eq:poly}.

\subsection{Choosing blocks to force the coefficient}\label{sec:group}

If there are no edges, F2 is vacuous. If \(b=0\), any one block passes
Lemma~\ref{lem:test} since \(f_I=1\). Otherwise call a block containing \(o\)
a \emph{top block}. Its branch consists of the nonroot vertices whose
\(Y\)-path from \(o\) starts with an edge of that block. The branches
partition the nonroot vertices. There are exactly \(b\) top blocks with a
red edge, since every red edge meets \(o\) and no block contains two.

Each connected block has a unique vertex nearest to the root in \(Y\),
measuring depth by edge count. Choose a block \(C\) with this vertex \(u\)
as deep as possible. No vertex of \(U=V(C)\setminus\{u\}\) has an incident
edge of \(Y\) outside \(C\). Its parent edge already lies in \(C\), so an
outside child edge would belong to a block starting strictly deeper.
If all blocks are top blocks, prefer a blue block. If all are red, choose
one containing an \(x_i\), which is possible since \(b>0\).

\newpage
\markright{Choosing a balanced group}
\step{Counting the additional blocks}
Put
\begin{equation}\label{eq:sets}
 S=\{i:x_i\in U\},\qquad R=S\setminus\{a(u)\},\qquad m=|R|.
\end{equation}
Since \(C\) is a tree, \(|U|=|C|\). We have \(r(C)\le m\le |C|\le p\). Indeed, a nontop block is blue. If we
chose a red top block, then \(u=o\) and \(S\ne\varnothing\).
There are \(b-r(C)\) other red top blocks. At most \(b-m\) of their
branches contain any old red endpoint indexed outside \(R\). Hence at least
\[
                    (b-r(C))-(b-m)=m-r(C)
\]
are available. Choose exactly this many red top blocks avoiding those
endpoints. Write \(H\) for their edge union and let \(I=C\cup H\).
Then \(r(I)=m\), and the group has at most \(1+m\le p+1\) blocks.

\step{Why one index is removed}
If \(i\notin S\), the path to \(x_i\) misses \(C\) by the choice of \(u\).
It also misses \(H\) since \(i\notin R\). Only columns in \(S\) of \(P_I\)
can be nonzero, so only the principal submatrix on \(S\) matters
in~\eqref{eq:poly}. For \(i\in S\) the contribution of \(C\) telescopes to
\(e_i-e_{a(u)}\). There are two cases.

\begin{enumerate}[label=\textit{(\roman*)},leftmargin=2.15em]
\item If \(a(u)\in S\), its exclusion from \(R\) prevents \(H\) from using
the top block of the branch containing \(C\). The principal submatrix is
\(\Id-e_{a(u)}\one^\top\) in \(S\) coordinates, with \(\one\) the all-ones
vector. This is an idempotent of rank \(|S|-1\). Its eigenvalues are one on the subspace of zero coordinate sum and
zero on the span of \(e_{a(u)}\). Thus \(f_I(t)=t^{|S|-1}=t^m\).
\item If \(a(u)\notin S\), the contribution of \(C\) on the principal
submatrix is the identity. The paths to all \(x_i\) with \(i\in S\) receive
the same contribution from \(H\). It is zero unless a selected top block
lies above \(C\). In that case the paths leave it at the same vertex \(w\)
on the way to \(u\), giving \(e_{a(w)}\) restricted to \(S\). The submatrix
is \(\Id+v\one^\top\) for zero or a unit vector \(v\), of determinant
\(1+\one^\top v\in\{1,2\}\). This is the leading coefficient at degree
\(|S|=m\), with the empty determinant interpreted as one.
\end{enumerate}
In both cases the two-way test succeeds. Figure~\ref{fig:group}
shows why \(a(u)\) need not count toward the required red total.

\begin{center}
\begin{tikzpicture}[font=\small]
 \begin{scope}
  \node at (-.2,2.7) {\itshape Old tree \(X\)};
  \foreach \i/\x/\y in {o/2/2.7,1/0/1.35,2/2/1.35,3/4/1.35,u/0/0,v/2/0,w/4/0}
    \coordinate (X\i) at (\x,\y);
  \foreach \i/\j in {1/u,2/v,3/w}{
    \draw[rededge] (Xo)--(X\i);
    \draw[tree] (X\i)--(X\j);
    \node[term,label=right:$x_{\i}$] at (X\i) {};
    \node[term,label=below:$\j$] at (X\j) {};}
  \node[chosen,label=above:$o$] at (Xo) {};
 \end{scope}
 \begin{scope}[xshift=7.2cm]
  \node at (-.2,2.7) {\itshape New tree \(Y\)};
  \foreach \i/\x/\y in {o/2.3/2.7,u/1/1.35,v/2.7/1.35,w/4.4/1.35,1/0/0,2/2/0,3/4.4/0}
    \coordinate (Y\i) at (\x,\y);
  \draw[rededge] (Yu)--(Yo)--(Yw) (Yo)--node[left=1pt,pos=.57,text=rust]{$H$}(Yv);
  \draw[tree] (Y1)--(Yu)--(Y2) (Yw)--(Y3);
  \node[ink] at (1,.42) {\(C\)};
  \foreach \i in {1,2,3}\node[term,label=below:$x_{\i}$] at (Y\i) {};
  \foreach \j in {u,v,w}\node[term,label=right:$\j$] at (Y\j) {};
  \node[chosen,label=above:$o$] at (Yo) {};
 \end{scope}
\end{tikzpicture}
\captionof{figure}{The index exclusion in~\eqref{eq:sets}. Thick edges are red.
In \(Y\) take \(C=\{ux_1,ux_2\}\) and all other blocks singletons.
Here \(a(u)=1\), \(S=\{1,2\}\), and \(R=\{2\}\). Choosing \(H=\{ov\}\)
gives a two-way exchange with \(D=\{ox_2,x_1u,x_2v\}\). The copies of
\(x_1u\) in the two trees are distinct.}
\label{fig:group}
\end{center}

\newpage
\markright{Contraction and facility pieces}
\subsection{Contracting and lifting the exchange}

Take \(D\) supplied by Lemma~\ref{lem:test}. Contract the forest \(D\) in
both \(X\) and \((Y\setminus I)\cup D\). The two residual trees have edge
sets \(X\setminus D\) and \(Y\setminus I\) on the same quotient vertices.
They still have equal red counts. Each remaining red edge meets the image
of \(o\). A blue edge may now meet that vertex, which explains the freedom
in F2. Every surviving block remains connected and loses no edge, since a
loop or a pair of parallel edges in either residual tree would contradict
that it is a tree.

Recurse on the smaller instance. For a later exchange, expand the
contracted vertices by reinstating the old forest \(D\). Expanding a
vertex to a tree preserves the tree property. This produces the required
exchange relative to \(X\), with \(D\) still present. Together with the
first exchange, the inserted and removed sets partition \(Y\) and \(X\),
respectively. This proves F2. The recursion never requires an arbitrary
collection of the resulting exchanges to be feasible together.

\section{The facility problem}\label{sec:fac}

Write \(n_J=|J|\). If \(n_J=0\), the empty solution is optimal. Otherwise
each input component containing clients needs a site, and there may be at
most \(k\) such components. These tests are sufficient by opening one site
in each and buying connecting trees. They also handle \(k=0\).

Remove cycles and unused components from an optimum. Keep one open
site per client tree and prune leaves other than clients and retained
sites. Neither cost increases, so optimality preserves both. Write \(q\) for the
remaining site count. The algorithm tries every integer from \(1\) through
\(\min\{k,n_J,|W|\}\).

For each feasible guess maintain a tree on \(J\cup\{o\}\), where \(o\) is a virtual
root. Its \(q\) root edges are red. An edge \(oj\) names a site \(f\) and
represents a path from \(f\) to \(j\). Blue edges represent paths between
clients. Each tree left by deleting \(o\) had exactly one red attachment, by
connectivity and acyclicity. Open the named sites and take the union of the paths, deleting cycles. Every client
is served, even if paths overlap or several red edges name the same site.

\subsection{A comparison tree with one red witness per site}

An \emph{ordinary piece} has between \(2\) and \(p\) distinct client
leaves and height at most \(h\). For a \emph{facility piece} take a client
subtree of height at most \(h\) with \(1\) to \(p\) distinct client leaves.
Choose \(f\in W\) in the same input component. Add a fork at \(f\) whose
left child is a separate site leaf at \(f\) and whose right child is the
subtree root. A single client leaf suffices, even at \(f\).

Apply the anchor rule, renaming the site label \(o\) only in the witness
tree. The top fork of a facility piece creates its only red witness.
Each block is connected with at most \(p\) edges. The extra level gives
harmonic factor at most \(A_{h+1}<\ln4\), including the stem. Enumerating
anchor choices attains this bound.

In each normalized optimal tree follow the stem from the site to the first
client or branching point. Its length may be zero. Binarize the client
subtree with clients as leaves and apply Lemma~\ref{lem:cuts} to this subtree
alone. Keep the stem on the top piece, shortcutting to its endpoint.
A single client needs only a site attachment. The total piece price is at
most \((1+1/h)C^\ast\). Each cut adds one piece and one label occurrence.
A tree with \(j\) clients therefore contributes \(j-1\) blue witnesses and
one red witness. The shared labels connect these witnesses to the root.

Over all trees this gives a spanning tree \(Y\) with \(n_J\) edges, exactly
\(q\) of them red. We can choose the patterns so that the sum of the
harmonic charges of the fresh pieces plus their opening charges is at most
\begin{equation}\label{eq:compare}
                      (\ln4)(1+1/h)C^\ast+F^\ast .
\end{equation}
The algorithm never has to guess the client groups of \(Y\).

\newpage
\markright{Searching with a hard budget}
\subsection{Initialization with an exact count}\label{sec:init}

Make every finite client-distance edge blue with its distance as cost.
For each finite site-client pair \(f,j\) add a red copy of \(oj\) of cost
\(\ell(f,j)+\phi_f\). Seek a minimum-cost spanning tree with exactly \(q\)
red edges, skipping a guess for which no such tree exists. Allow different
red copies to name the same site. Only the red \emph{edges} are subject to this exact
count. In particular, repeated names give a feasible physical solution
with fewer than \(q\) distinct open sites.

\begin{lemma}\label{lem:init}
An optimal initial tree for each attainable red count can be found in
polynomial bit time. For the count of the normalized optimum the initial
cost is at most \(2C^\ast+F^\ast\).
\end{lemma}
\begin{proof}
Add a common parameter \(\lambda\) to every red cost. Sweep from below all
red-blue crossing values to above all of them. A blue edge of cost \(a\) and a red
edge of cost \(b\) cross at \(\lambda=a-b\). Fix the order within each color.
At a crossing, every tied group starts red-first and ends blue-first.
Pass between these orders by adjacent swaps within the group, running
Kruskal's algorithm at every intermediate order. Each gives a minimum
tree at the crossing, even if several groups tie at the same parameter.

A swap can change the red count by at most one. The component partition
after scanning the two edges is the same in both orders, so all later
decisions agree. The extreme orders maximize and minimize the red count,
respectively, since Kruskal takes a maximal forest of the first color.
Thus no intermediate count is skipped. For a fixed count \(q\) the term
\(\lambda q\) cancels in every cost comparison. There are at most as many
swaps as red-blue pairs. If there is no crossing, one order suffices.

For the correct count, double each optimal tree and start a walk at its
site. Shortcut to clients in order of first visit, omitting the return
to the site. A client at the starting site is visited at once. This gives
one red edge followed by a blue path per tree. Together they form a
spanning tree at the claimed cost, paying each retained opening once.
\end{proof}

\subsection{Search and termination}

Each initial witness has a private path of load one. In addition to
\eqref{eq:shares}, charge every live red witness its own opening cost,
even for a repeated site. Write \(A\) for their sum. The potential is
\(\Phi=\Phi_E+A\). The decoded cost is at most \(B+A\le\Phi\). Deleting
a red witness releases its entire opening charge, even if some surviving
client path still passes through that site.

\step{Sharing within a piece}
Let a free site \(f\) have unit edges to clients \(x,y\), with a direct edge
\(xy\) of cost \(1.9\). Buying \(fx\) and the shortest \(xy\) path separately
costs \(2.9\). A single facility piece can use \(fx\) for the red witness and
\(xfy\) for the blue one. Its two arms have loads two and one. The insertion
charge is \(H_2+H_1=2.5\) and the physical cost is two.

\step{A move}
Enumerate one to \(p+1\) fresh pieces as in Section~7.1. Each client tree
has height at most \(h\) and at most \(p\) leaves. The minimum is two for an
ordinary piece and one for a subtree attached to a site \(f\in W\). Try all
legal shapes, labels, positions and anchor choices. Insert all the new
witnesses. Enumerate sets
of old witnesses of the same size and red count, keeping a replacement
only if the resulting graph is a tree. Each accepted move retains exactly
\(q\) red witnesses. Evaluate the full potential change by recomputing
the loads of surviving copies and pricing the fresh copies separately.
Execute a largest positive decrease, or stop if none exists. Break ties
in a fixed order. In each branch make at most \(hn_J+1\) moves and save
the least expensive decoded solution seen, including initialization.

\newpage
\markright{Cost of the facility solution}
\subsection{The opening term in the comparison}

\begin{proof}[Proof of Theorem F1]
Use the branch with the correct \(q\). Apply F2 to the current tree \(X\)
and a fresh copy of the comparison tree \(Y\) from Section~7.1. Its blocks
are the witness sets of the comparison pieces. The copies have new
identities even when an endpoint pair is already in \(X\). Each individual
exchange \((D_i,I_i)\) given by F2 occurs in the search.

Augment each old share \(w_j\) by the opening charge of \(j\) if it is red,
and call the resulting share \(\bar w_j\). Let \(\Psi_i\) include the
harmonic and opening charges of the new group \(I_i\). Exchanging this
group alone decreases the potential by at least
\(\sum_{j\in D_i}\bar w_j-\Psi_i\). These lower bounds all use the old
loads in \(X\). Since the \(D_i\) partition the old edges and the \(I_i\)
partition the new ones, the largest nonnegative decrease \(g\) satisfies
\begin{equation}\label{eq:gain}
 \begin{aligned}
 n_J g
 &\ge \sum_i\left(\sum_{j\in D_i}\bar w_j-\Psi_i\right)\\
 &\ge B+A-(\ln4)(1+1/h)C^\ast-F^\ast .
 \end{aligned}
\end{equation}
Here the number of groups is at most \(n_J\), and the second line uses
\eqref{eq:compare}. No two exchanges have to be performed together.

Suppose the current decoded cost exceeds \((\ln4+\eps)C^\ast+F^\ast\) and
\(C^\ast>0\). Using \(B+A\) as an upper bound on the decoded cost gives
\[
             n_J g>(\eps-\ln(4)/h)C^\ast>C^\ast/h ,
\]
since \(h\eps\ge8\). All decoded solutions are feasible. Thus the potential
is at least \(C^\ast+F^\ast\) at every step and at most \(2C^\ast+F^\ast\) initially
by Lemma~\ref{lem:init}. The same \(F^\ast\) occurs at both ends of this
interval. This cancellation bounds the entire decrease by \(C^\ast\), even
if \(F^\ast\) is arbitrarily large compared with \(C^\ast\). A branch
remaining above the target could neither stop nor execute \(hn_J\) such
moves. If \(C^\ast=0\), initialization is already optimal. Taking the least
actual cost over all branches proves the guarantee.

\step{Bit complexity}
There are at most \(n_J\) guesses. For a move we insert at most
\(p(p+1)\) edges, and remove the same number. The trees being inserted
have \(O(p^2)\) nodes in total. Their enumeration and that of all deletion
sets take at most
\[
      (p+1)^{O(p^2)} (|V|+n_J+1)^{O(p^2)}\poly(L)
\]
bit operations per step. At most \(n_J\) pieces keep a live witness. Path
loads only decrease after insertion, so they are at most \(h+1\).
Scaling by the product of all input denominators and using \((h+1)!\)
for harmonic charges allows exact recomputation at each step. There are \(O(n_J^2+n_J|W|)\) auxiliary edges in Section~\ref{sec:init}.
The number of crossings is at most the square of this quantity. Crossing
values use differences of scaled costs, and one can use one unit below
or above the extreme values for the two end orders.
The resulting bit lengths and the total number of operations are polynomial
in \(L\) for every fixed \(\eps\).
\end{proof}

\newpage
\markright{Sources and references}
\section*{Sources and scope of verification}
\addcontentsline{toc}{section}{Sources and scope of verification}

This manuscript combines two research notes. The following identifiers
refer to their statements. The proofs here are self-contained apart from
standard facts about graphs, determinants, prime numbers and linear
programming.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Statement & Mathematical source & Argument in this paper\\
\midrule
K1 & Component-count note~\cite{knote} & Sections 2--5\\
K2 & Component-count note~\cite{knote} & Section 5.2, using K1\\
F1 & Facility note~\cite{fnote} & Sections 2, 6 and 7\\
F2 & Facility note~\cite{fnote} & Section 6\\
\bottomrule
\end{tabular*}
\end{center}

F1 uses the bounded-height decomposition and harmonic estimate from the
component-count note. It does not need that note's LP or its search over
color tables. The elementary tests distributed with the notes cover small
instances of the refund identity and the existence of one two-way exchange.
The general claims rest on the arguments above.

\step{Disclosure}
This is an AI research candidate. OpenAI models working through Codex
developed the arguments, wrote the manuscript and performed informal
checks. Model checks can share blind spots. No human proof review is
claimed. The manuscript has not been peer reviewed or formally verified.
LamKappa serves solely as release maintainer. No human mathematical
authorship, institutional endorsement or priority is claimed.

\step{Reuse}
The original text, figures and \LaTeX{} source are offered under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} to the extent
applicable rights are held. The companion scripts have separate licenses.

\begingroup
\small
\renewcommand{\refname}{References}
\phantomsection

\endgroup

\end{document}